\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,microtype,xcolor}
\usepackage[unicode,colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdfauthor={Nikita Lebedev},pdftitle={Counterexamples to a conjecture of Buser and Courtois on Laplace spectra}}
\newcommand{\RR}{\mathbb R}
\newcommand{\FF}{\mathbb F}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\PSL}{\mathrm{PSL}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{bracketleftbigg}{005B}
  \pdfglyphtounicode{bracketrightbigg}{005D}
  \pdfglyphtounicode{integraltext}{222B}
  \pdfglyphtounicode{integraldisplay}{222B}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{radicalbig}{221A}
  \pdfglyphtounicode{radicalBig}{221A}
  \pdfglyphtounicode{bracelefttp}{23A7}
  \pdfglyphtounicode{braceleftmid}{23A8}
  \pdfglyphtounicode{braceleftbt}{23A9}
\fi
\begin{document}
\title{Counterexamples to a conjecture of\\Buser and Courtois on Laplace spectra}
\author{Nikita Lebedev}
\date{January 2, 2027}
\maketitle

\begin{abstract}
How many eigenvalues determine the Laplace spectrum of a closed
hyperbolic surface? Buser and Courtois conjectured that a bound
depending only on the genus would suffice. We disprove this for
every $g\ge2$. Given any positive integer $N$, we construct
$2^{\lceil g/2\rceil}$ surfaces of genus $g$ with the same first
$N$ eigenvalues, counted with multiplicity, and pairwise distinct
full spectra. The surfaces are double covers of a common orbifold.
They share every eigenvalue up to $2$. As the common systole $s$
tends to zero, the number of these eigenvalues grows as
$\sqrt7\,(g-1)\pi^{-1}\log(1/s)+O_g(1)$. A twist estimate uniform
in genus and eigenvalue index gives differences exponentially small
in $1/s$ up to energy $b^2/s^2$ for each fixed $0<b<2\pi$.
\end{abstract}

\section{The result}

We consider closed connected orientable surfaces of curvature $-1$.
We list the eigenvalues of the nonnegative scalar Laplacian in
increasing order, starting at zero and counting multiplicities.
Buser and Courtois~\cite[pp.~523--524]{BC} proved that for surfaces
of genus $g$ with injectivity radius at least $\epsilon>0$, the first
$m(g,\epsilon)$ eigenvalues determine the whole spectrum. They
conjectured that $m$ could depend on $g$ alone.

\begin{theorem}\label{thm:main}
For each $g\ge2$ and arbitrarily small $s>0$ there are
$2^{\lceil g/2\rceil}$ hyperbolic surfaces of genus $g$
with common systole $s$ and pairwise distinct Laplace spectra.
The following lists agree, with multiplicities.
\begin{enumerate}
\item The Laplace eigenvalues at most $2$. Their number is
$\frac{\sqrt7\,(g-1)}{\pi}\log(1/s)+O_g(1)$.
\item The primitive closed geodesic lengths below
$2\log(1/s)$.
\end{enumerate}
\end{theorem}

Both surfaces must be allowed to vary. For any \emph{fixed}
surface, a finite initial list does determine its spectrum
among genus-$g$ surfaces. Indeed, if a sequence of surfaces
agrees with it on increasingly long lists, their eigenvalue counts
through $1$ eventually agree as well. By~\cite[(1.2)]{BC} their
injectivity radii are bounded below, so the theorem of Buser
and Courtois applies.

Each family consists of double covers of one orbifold, a surface
when $g$ is odd. Long collars supply arbitrarily many low
eigenvalues from the base. By making each short cuff lift to
a single curve, we keep all new eigenvalues above $2$.
Crossing $1/4$ is essential, since at most $2g-2$ eigenvalues
can lie in $[0,1/4]$ by Otal and Rosas~\cite{OR}.
For related stability results on covers see~\cite{BM,BMP}.

\section{The blocks}

Make a hyperbolic sphere $P$ with four cusps by replacing
the four faces of a tetrahedron by ideal triangles.
On each identified side match the points of tangency
with the incircles. Every end is a complete cusp.
Indeed the horocycles in each triangle joining consecutive
points of tangency match to give closed horocycles.
Take the quotient $Q$ by a half-turn of the tetrahedron
exchanging two pairs of vertices. This map has exactly
two fixed points, at the marked points of a pair of
opposite edges, so $Q$ is a sphere with two cusps and
two cone points of order two.

On each block take the double cover given by sending every
peripheral loop and every cone loop to one in $\FF_2$. The
relation holds because there are four loops. Both covers are
connected smooth surfaces. Hatcher and Petri~\cite[proof of Theorem~1.2]{HP}
use the same peripheral character to exclude new eigenvalues in
$[0,1/4)$ for any four-punctured sphere.

Roelcke's argument for modular cusp forms, as presented
in~\cite[Theorem~11.4]{Iwa}, gives the lower bound
$3\pi^2/(2q^2)$ at maximum cusp width $q$. At $q=6$ this
already suffices for a counterexample. A radial estimate
will give agreement all the way to $2$.

\begin{lemma}\label{lem:gap}
On each of these two covers the Rayleigh quotient of any
nonzero odd $H^1$ function for the deck involution is at least
$401/200$.
\end{lemma}

\begin{proof}
Both blocks are quotients by finite-index subgroups of
$\PSL_2(\ZZ)$. Indeed develop the first triangle to
$(0,1,\infty)$ in the upper half-plane and each neighbor
by reflection across the common edge. This gives the usual
modular triangulation since the marked sides have no shift.
Its orientation-preserving symmetries lie in $\PSL_2(\ZZ)$,
as is seen by taking one ordered triangle to another.
The half-turn preserves the triangulation. At each cusp
of $P$ the modular translation width is three, since
three triangle corners meet there and each has width one
after moving the vertex to infinity by a modular transformation.
The cusp widths of $Q$ are the same since the involution
exchanges cusps in pairs.

Take the modular horoballs, the translates of
$\{\Im z>h\}$ for $h=\sqrt3/2$, one per rational ideal
point including infinity. These cover the plane up to a
null set by the usual modular fundamental domain. Their
multiplicity is at most two. Indeed for threshold one
the horoballs have disjoint interiors, by the transformation
law for height. At a point common to two enlarged balls,
use a hyperbolic isometry to move the point to $\mathrm i$
and one center to infinity. Enlargement by distance $\log(1/h)$
multiplies the height threshold at infinity by $h$ and the
diameter at a finite center by $1/h$. The first original horoball starts at height $c<1/h$,
and the other has Euclidean diameter $b\le c$ and base
point $v\in\RR$ with $1+v^2<b/h$. Hence the sine of half
the angle between the two unit directions is
$(1+v^2)^{-1/2}>h$. Pairwise inner products would be
less than $-1/2$ in a triple overlap, contradicting the
nonnegativity of the squared norm of their sum.
Moreover above height $1/h$ there is no overlap at all,
since every competing horoball has diameter at most $1/h$.

On the double cover take the corresponding immersed cusp
regions, one per lifted cusp, by quotienting each horoball
by its stabilizer. They have the same covering and multiplicity
bounds since the cusp points of any finite-index subgroup
are the same. In the modular coordinate the period upstairs
is six and an odd function changes sign under translation
by three. Each horizontal Fourier frequency has absolute
value at least $\pi/3$. Horizontal energy alone therefore
gives a global lower bound $h^2(\pi/3)^2/2=\pi^2/24>1/3$,
since the cusp regions cover with multiplicity at most two.
Even this bound would yield arbitrarily long common
initial lists at level $1/3$.

Write $r=\log(\Im z/h)$ and $d=\log(4/3)$. Weight the
energy by $w=1/2$ up to $r=d$ and by $w=1$ thereafter.
For a Fourier coefficient $f$ the weighted energy is at
least a common factor times
\[
        \int_0^\infty w(|f'|^2+a^2e^{2r}|f|^2)e^{-r}\,dr ,
               \qquad a=9/10< h\pi/3 ,
\]
with squared norm given by the same factor times
$\int_0^\infty |f|^2e^{-r}\,dr$.
With $z=ae^r$, $c=16/5$, $\tau=3/4$, $b=51/50$, use
\[
       q(r)=
       \begin{cases}
            cr/(1-\tau r), & 0\le r\le d,\\[1mm]
            z-b/(z+1/2), & r>d .
       \end{cases}
\]
Completing the square with $w|f'+qf|^2$ leaves the
coefficient $w(z^2+q'-q-q^2)$ away from the jump.
There is no boundary term at zero, and the jump of
$wq$ contributes a nonnegative term since
\[
       wq(d-)
        < \frac{c\cdot0.29}{2(1-\tau\cdot0.29)}
        < \frac35
        = wq(d+).
\]
Indeed $d<0.29$ and $ae^d=6/5$.

On the first interval $a^2=81/100$ and
$e^{2r}\ge1+2r+2r^2$ give
\[
  z^2+q'-q-q^2\ge\frac{401}{100}
          +\frac{r}{(1-\tau r)^2}
           \left[
             \frac{81}{50}(1+r)(1-\tau r)^2+
                 c\big(2\tau-1+(\tau-\tau^2-c)r\big)
           \right].
\]
Both terms in brackets decrease through $r=0.29$,
where their sum exceeds $0.08$. On the second interval
\[
         z^2+q'-q-q^2=2b+\frac{b(z-b)}{(z+1/2)^2}
                          \ge 2b .
\]
Thus the weighted residual is at least $401/200$
on both intervals. Apply the argument first to smooth odd
functions of bounded height support. A cutoff in logarithmic
height pulled back from the base preserves oddness and gives
convergence in $H^1$ by taking its transition out the cusps.
Smooth approximation followed by antisymmetrization then
gives the result for odd $H^1$ functions.

The sum of the weighted cusp energies is at most the surface
energy, whereas the sum of the unweighted squared norms
dominates the surface squared norm. This proves the lemma.
\end{proof}

\section{The covers and their common initial data}

For $g=2k+1$ take $k$ copies of $P$. For $g=2k$ take
$k-1$ copies of $P$ and one of $Q$. Pair the cusps according to a cycle
through all $k$ blocks, with an extra loop at each four-cusp block.
Allow a single loop for a cycle of size one and parallel edges
for size two. Replace the cusps by short geodesic boundaries
of common length $u$ and glue each pair by an orientation-reversing
isometry. Denote the closed oriented base orbifold by $O_u$.
There are $g-1$ gluing curves.

To perform the deformation, replace every ideal triangle by
the right-angled hexagon with three alternating short sides
of length $u/3$. Identify its long sides by the tetrahedral
pattern, with midpoints matched. Each boundary has length
$u$ and the half-turn persists, so one can take the quotient
on the cone block. In the limit the hexagons tend to the
marked ideal triangles. Indeed the three long sides are
equidistant from the center and their outward normals have
pairwise angular separation $2\pi/3$ as seen from that point.
If $R$ is their distance to the center, the distance between
neighboring lines gives
\[
                   \cosh(u/3)=\tfrac12+\tfrac32\sinh^2R
\]
by the inner product of their unit normals in the hyperboloid
model. Thus the lines tend to the three sides of an ideal
triangle, with midpoints tending to incircle tangencies.
In particular there is smooth convergence on compact
truncations of the limiting blocks.

On each block use its specified double cover. Each boundary
has a connected lift, and each gluing has two possible lifts,
differing by the involution. This gives closed connected
oriented surfaces, smooth also over the cone points. The two
kinds of lifted blocks have Euler characteristics $-4,-2$,
so every resulting surface has genus $g$. Changing sheets on a block
toggles the signs on edges with just one endpoint there.
Delete one edge of the cycle to obtain a spanning path.
By successive sheet changes we may set all signs on the path to zero.
The remaining choices are the sign on the closing edge and one per
extra loop. These record the sums around the cycles, which sheet
changes preserve. Thus there are $(g-1)-(k-1)=\lceil g/2\rceil$
independent signs, giving distinct monodromy characters $\chi$
on the orbifold group. Write $S_{\chi,u}$ for the covers.

\paragraph{Passing the gap to closed surfaces.}
For all sufficiently small $u$ every odd Rayleigh quotient
on these surfaces exceeds $2$. Otherwise take odd functions
of norm one and energy at most $2$ along a sequence tending
to the cusp limit, keeping the same gluing signs after
extraction. In a collar of a lifted gluing curve write the
metric as
\[
                 dr^2+(2u)^2\cosh^2r\,dt^2,\qquad t\in\RR/\ZZ .
\]
The involution translates $t$ by $1/2$. Each circle therefore
has mean zero for these functions. Cut each side of the collar
at a fixed small circumference $0<\eta<1$, writing $D$ for its
distance to the waist. These collars are disjoint by the
collar theorem~\cite{Buser}. At depth $x=D-|r|$ from the cut
the circle length is at most $2\eta e^{-x}$. Poincar\'e on
the circles bounds the squared mass at depths at least $R$
by $C e^{-2R}$ times the energy. The cuts converge to the
corresponding horocycles on each limiting piece, as is also
seen from the normal coordinates of the short sides of the
hexagons.

Rellich compactness on compact truncations gives a subsequential
limit on the disjoint union of the complete lifted blocks.
Use identifications lifted from the base to preserve oddness.
The tail estimate gives total norm one, and weak lower
semicontinuity gives energy at most $2$. This contradicts
Lemma~\ref{lem:gap}. The invariant functions are precisely
the pullbacks from $O_u$. Pullback doubles both energy and
squared norm, also in the orbifold charts at cone points.
Hence the lists agree through $2$, including multiplicities.

\paragraph{The common lengths.}
For each fixed $u$ the odd gap persists under a sufficiently
small change of the marked base metric, by the variational
principle. Section~\ref{sec:separate} will separate all the
spectra by one such perturbation. Choose it small enough to
preserve smooth convergence on a growing exhaustion by compact
truncations and to keep the gluing curves simple, disjoint,
away from the cone points and of lengths in $[u-u^2/4,u+u^2/4]$.
Each has a single lift of twice its length in every cover.
All other primitive lengths stay bounded below, since their
geodesics must meet a uniformly thick compact truncation.
Thus the common systole satisfies $s\sim 2u$ and all lifted
cuffs have lengths at most $s+s^2$ for small $u$.

A lifted cuff of length $l\le s+s^2$ has a collar of half-width
$\log\coth(l/4)>\log(1/s)$ for small $s$, since
$\tanh(l/4)<1-e^{-l/2}\le l/2\le s$.
These collars are disjoint by the collar theorem, and a crossing
geodesic has length greater than $2\log(1/s)$. Geodesics disjoint from
the gluing curves occur in the same cut pieces on all the covers,
with the same periods. This gives the stated length agreement.

\paragraph{Counting eigenvalues.}
Write $N_S(E)$ for the count through $E$ on a member $S$.
We give a direct proof of the accumulation estimate needed here
(cf.~\cite{JZ}). Uniformly for $b$ in any compact interval
$I\subset(0,\infty)$,
\[
       N_S(1/4+b^2)=\frac{2b(g-1)}{\pi}\log(1/s)+O_{g,I}(1).
\]
Cut the $g-1$ collars at a fixed circumference small enough
that all nonconstant circle modes have energy above
$1/4+\max_{b\in I} b^2$. Each half-width is
$W=\log(1/s)+O_{g,I}(1)$. In the radial mode, multiplication by
$\sqrt{\cosh r}$ gives the operator
$-\partial_r^2+\tfrac14+\tfrac14\cosh^{-2}r$.
At energy $1/4+b^2$, let $f$ solve the transformed equation
with $(f,f')=(0,1)$ at $-W$. The continuous angle
$\theta=\arg(f'+\mathrm i b f)$ satisfies
\[
 \theta'=b-\frac{\sin^2\theta}{4b\cosh^2 r},
 \qquad \theta(W)-\theta(-W)=2bW+O_I(1).
\]
By Sturm oscillation the radial Dirichlet count is
$2bW/\pi+O_I(1)$. Extension by zero gives the lower bound.
For the upper bound, imposing Neumann conditions at the cuts
adds at most two radial eigenvalues per collar by the variational
principle. The complementary pieces converge smoothly up to
the boundary, so their Neumann counts stay bounded.
This proves the formula. Taking $b=\sqrt7/2$ gives the stated
count. On compact subintervals of $(1/4,2]$ the jumps in this
counting function are bounded, so the number of distinct shared
eigenvalues also tends to infinity.

Taking $u=2\epsilon$ gives injectivity radius $s/2\ge\epsilon$
for small $\epsilon$. Once we separate the spectra this yields
$m(g,\epsilon)\ge\sqrt7\,(g-1)\pi^{-1}\log(1/\epsilon)-O_g(1)$
for any determining bound in the theorem of Buser and Courtois.

\section{Separating the full spectra}\label{sec:separate}

Fix two distinct covering characters $\chi,\chi'$.
We first separate their spectra at a different marked metric.
Their difference is nonzero on some simple cycle of the gluing graph.
Realize this cycle by an embedded circle $\alpha$ in the regular
part of the orbifold, joining the relevant boundary circles by an
arc in each block. It is nonseparating since it crosses one of
the gluing curves exactly once. After interchanging the characters,
$\chi(\alpha)=0$ and $\chi'(\alpha)=1$.

Let $T_\alpha$ be a Dehn twist about $\alpha$, supported
away from the cone points. Use a marking of the original
short-cuff metric for which the short curves are now the
images $T_\alpha(c)$ of the gluing curves $c$. Modulo two,
\[
 \chi(T_\alpha(c))=\chi(c)+(c\cdot\alpha)\chi(\alpha),
\]
and similarly for $\chi'$. Thus the first character is still
one on every short curve. The second is zero on at least one
of them. In the first cover every such curve lifts to a
single curve of length $2u$, while in the second some lift
to curves of length $u$. Remove collars at a fixed small
boundary circumference in the base and lift them to each cover.
Their complements upstairs are finite covers of compact
truncations and converge smoothly. Any closed geodesic confined
to a collar runs along its waist, while any other geodesic
meets a uniformly thick truncation. Thus for small $u$ the
systoles are $2u$ and $u$. The length-spectrum theorem for
closed hyperbolic surfaces~\cite{Buser} distinguishes the
Laplace spectra.

To return to the required neighborhood, pass to the common
normal surface cover corresponding to the intersection of the
kernels of all the characters. It is smooth since every character
is nontrivial on each cone generator. Work with smooth
deck-invariant hyperbolic metrics there, in the smooth topology.
Let $g_0$ lift any initial metric and $g_1$ the separating
metric above. The twist is supported away from the cone
points, so the latter lift is smooth as well. Uniformize
the invariant metrics $h_t=(1-t)g_0+tg_1$, $0\le t\le1$, in their
conformal classes. The resulting metrics $e^{2v_t}h_t$ are invariant
by uniqueness and depend real analytically on $t$. Indeed with the
nonnegative Laplacian the curvature equation is
\[
                   \Delta_{h_t}v_t+K_{h_t}+e^{2v_t}=0 .
\]
The linearization in $v$ is $\Delta_{h_t}+2e^{2v_t}$, invertible
between the usual H\"older spaces of orders two apart by positivity
and elliptic theory. Apply the real analytic implicit function
theorem. The path descends to the same marked orbifold and to
each surface cover.

For $z>0$ the trace of $(\Delta_t+z)^{-2}$ on either closed surface
is real analytic along this path. Indeed $(\Delta_t+z)^{-1}$ is
analytic from a fixed $L^2$ space to $H^2$ by inversion, and
$H^2\to L^2$ is Hilbert--Schmidt in dimension two. Equivalent
volume norms do not change the trace. Some $z>0$ distinguishes
the traces at $t=1$, since the meromorphic sum of the inverse
squares records all eigenvalues and multiplicities at its poles.
It follows that the spectra differ at points arbitrarily close
to $t=0$. Continuity of the resolvent makes the
inequality of the traces open. Intersecting the
finitely many open dense sets for the different pairs gives a
single arbitrarily small perturbation with all the desired
inequalities. This proves Theorem~\ref{thm:main}.\hfill$\square$

\section{Exponential accuracy under a twist}
\label{sec:twist}

The covers differ only by twists along the lifted cuffs.
We give a bound valid in every genus for the change in
each eigenvalue under simultaneous twists.

For the first positive eigenvalue, Gro\ss e and Rupflin
\cite[Theorem~1.2, (1.6) of the preprint]{GR} obtained a fourth-order bound
in the length of a short separating geodesic for the twist
derivative, assuming control of the complementary thick part.
Peng and Wu~\cite[equation~(9) and Proposition~3]{PW} give
a genus-three example with a triple first positive eigenvalue
asymptotic to $2d/\pi^2$ as the cuff length $d$ tends to zero.
Their quarter-turn shifts one branch by
$(64/\pi^4+o(1))d^2e^{-2\pi^2/d}$. Thus their result implies
that at any fixed positive energy cutoff the exponential rate
$2\pi^2$ below cannot be increased, even with polynomial losses.

\begin{theorem}\label{thm:uniform}
There are absolute constants $s_0,C>0$ with the following
property. Let $X$ be a closed hyperbolic surface and $0<s\le s_0$.
Obtain $Y$ by twisting
along disjoint simple closed geodesics of lengths at most $s$.
Write the twists in turns as $\tau_i\in[-1/2,1/2]$ modulo one
and set $\tau=\max_i|\tau_i|$. For every $j$, with
$\lambda=\min(\lambda_j(X),\lambda_j(Y))$, we have
\begin{equation}\label{eq:univ}
    |\lambda_j(X)-\lambda_j(Y)|
       \le C\tau\lambda\min\{s,\,\exp[-\pi(2\pi/s-\sqrt{\lambda})_+]\}
\end{equation}
where $x_+=\max(x,0)$.
\end{theorem}

\begin{proof}
Assume $\lambda=\lambda_j(X)>0$. The case of zero
is immediate. Let $E$ be the whole spectral subspace
of $X$ through $\lambda$. At each of the curves use
collar coordinates with metric
\[
          dr^2+l_i^2\cosh^2 r\,dt^2,\qquad
                     t\in\RR/\ZZ,\quad l_i\le s .
\]
For $u\in E$ write $v_i$ for its projection onto the
nonconstant circle modes on collar $i$. We shall prove,
for every unit $u\in E$,
\begin{equation}\label{eq:strip-energy}
 \sum_i\int_{|r|\le s}|\nabla v_i|^2\,dA_i
       \ll \lambda\exp\!\left(-\pi(2\pi/s-\sqrt\lambda)_+\right).
\end{equation}
All the collars used below are disjoint by the collar theorem.

Put $V(r)=(2\pi/s)^2\cosh^{-2}r$, $a=\sqrt{\lambda+100}$.
When $a<2\pi/s$ define $R$ by $V(R)=a^2$ with $R>0$,
and otherwise set $R=0$. The collar theorem gives
half-width at least $\log\coth(s/4)>R+1$ for small $s$,
since $R\le\log(4\pi/(10s))$ there. Write
\[
        I=\int_0^R \sqrt{V(x)-a^2}\,dx
                =\frac{\pi}{2}(2\pi/s-a)_+ ,
\]
with the empty integral zero. Indeed differentiation in
$a$ followed by $y=\sinh x$ gives derivative $-\pi/2$
below $2\pi/s$, and the integral vanishes there at the
endpoint. Since $a-\sqrt\lambda\le10$, it suffices to
bound the strip energy by $O(\lambda e^{-2I})$.
If $R\le2s$, then $I\le4\pi$ and the energy bound $\lambda$
suffices, since $s<\log\coth(s/4)$ for small $s$.

Suppose $R>2s$. Use the direct sum of the flat circle
spaces $L^2(\RR/\ZZ,dt)$ and set
\[
      F_u(r)=(\sqrt{l_i}\,v_i(r,\cdot))_i,\qquad
      A(r)=\max_{\substack{u\in E\\\|u\|=1}}\|F_u(r)\| .
\]
The norm on the right is in this direct sum.
In particular $\|F_{\Delta u}(r)\|\le\lambda A(r)$
for a unit vector, since $\Delta E\subset E$.
The tangential energy at radius $r$ summed over the
collars is at least $V(r)\cosh r\,\|F_u(r)\|^2$ by
the circle Poincar\'e inequality. On $[R,R+1]$,
$V\ge e^{-2}a^2$, so
\[
      \int_R^{R+1}\|F_u\|^2\,dr\le
               \frac{e^2\lambda}{a^2\cosh R},\qquad
      \int_R^{R+1}\|F'_u\|^2\,dr\le\frac{\lambda}{\cosh R}.
\]
Integrating the derivative of $\|F_u\|^2$ and using
Cauchy--Schwarz, also on the opposite end, gives
\[
              A(\pm R)^2\ll\frac{\lambda}{a\cosh R}
                                   =\frac{\lambda s}{2\pi}.
\]

Let $p(r)=\sqrt{V(r)-a^2}$ on $(-R,R)$ and take
\[
            B(r)=\cosh\left(\int_0^r p(x)\,dx\right).
\]
Since $p'+p\tanh r=-a^2\tanh r/p$, we have
\[
         B''+\tanh r\,B'\le(V-a^2)B .
\]
The maximum of $A/B$ occurs at an endpoint. Indeed
at a positive interior maximum choose a unit vector
$u$ attaining $A$ there and put $h(r)=\|F_u(r)\|$.
Then $h/B$ also has a local maximum there. At that
point the collar equation gives
\[
\begin{split}
 h''+\tanh r\,h'
   &\ge h^{-1}\Re\langle F_u''+\tanh r\,F_u',F_u\rangle\\
   &\ge V h-\|F_{\Delta u}\|\ge (V-\lambda)h .
\end{split}
\]
The first inequality uses convexity of the norm.
The second follows from the tangential energy bound
and the nonnegative Laplacian convention. But at
this maximum the left side is at most
$(h/B)(B''+\tanh r\,B')$, impossible since $a^2>\lambda$.
No differentiability of $A$ is needed.

On $|r|\le2s$ we have $B(r)\le\cosh(4\pi)$, whereas
$B(\pm R)=\cosh I$. Thus $A(r)^2\ll\lambda s e^{-2I}$
on this strip. For a radial cutoff $\chi$ equal to one
on $[-s,s]$, zero outside $[-2s,2s]$, and
$|\chi'|\le2/s$, test the equation against $\chi^2 v_i$
in each collar. The circle projection commutes with
radial derivatives, and the constant modes are orthogonal
for the energy as well as the norm. We obtain
\[
\begin{split}
 \sum_i\int|\nabla(\chi v_i)|^2\,dA_i
 &= \int\big(\chi^2\Re\langle F_{\Delta u},F_u\rangle+
                    |\chi'|^2\|F_u\|^2\big)\cosh r\,dr\\
 &\le (\lambda+4/s^2)\int_{-2s}^{2s} A(r)^2\cosh r\,dr
       \ll \lambda e^{-2I},
\end{split}
\]
because $\lambda\le4\pi^2/s^2$ in this case.
This proves \eqref{eq:strip-energy}.

Transfer $E$ to $Y$ by interpolating the change of $t$
across each waist strip $[-s,s]$, with derivative
$O(\tau/s)$. This preserves area. The shear in orthonormal
frames is $O(\tau)$ since $l_i\cosh r\le s\cosh s$.
The constant circle mode remains unchanged and stays
orthogonal to all other modes for both the norm and energy.
Thus the change in energy of each unit vector is bounded
by an absolute constant times $\tau$ times the strip energy
in \eqref{eq:strip-energy}. Apply the min--max principle
to the transferred subspace. This gives the exponential bound.
For the other bound interpolate instead across $[-1,1]$.
The shear is then $O(\tau s)$, since $l_i\cosh r\le s\cosh 1$.
The total energy is at most $\lambda$, so the same argument
bounds the change by $O(\tau s\lambda)$.
\end{proof}

For the families in Theorem~\ref{thm:main}, fix $0<b<2\pi$ and
$\epsilon>0$. At every index $j$ for which some member has
$\lambda_j\le b^2/s^2$, the largest and smallest $j$th
eigenvalues in the family differ by at most
\[
             \exp\big(-(\pi(2\pi-b)-\epsilon)/s\big)
\]
for small $s$. Indeed apply~\eqref{eq:univ} to the extremal pair with
cuff bound $s+s^2$. This changes the exponent by a bounded amount
and the factor $O_b(s^{-2})$ is absorbed by $e^{\epsilon/s}$.
There are at least $c_{g,b}s^{-2}$ such indices. A fixed thick disc
contains this many disjoint discs of radius $C_b s$. Choose $C_b$
large enough for their first Dirichlet eigenvalues to be at most
$b^2/s^2$ for small $s$, by rescaling to the Euclidean unit disc.
Now apply the variational principle.

\paragraph{Formal verification.}
The \href{https://github.com/Farland-science/initial-spectra}{Lean supplement}
checks the weighted inequality for real modes on finite intervals
with a zero at the outer endpoint, the angular packing and collar width
inequalities, and the count of gluing choices on the cycle with loops. The geometric and
spectral arguments are given here.

\paragraph{AI assistance.}
Generative AI tools assisted with proof exploration, verification
code, and editing. The author is responsible for the paper's
entire content.


\begin{thebibliography}{10}
\small
\setlength{\parskip}{0pt}
\setlength{\itemsep}{2.5pt plus 0.5pt minus 0.5pt}
\bibitem{BM} W.~Ballmann and S.~Mondal,
\href{https://doi.org/10.1093/imrn/rnae259}{Spectral instability of coverings},
\emph{Int. Math. Res. Not.} (2025), no.~1, rnae259.
\bibitem{BMP} W.~Ballmann, S.~Mondal and P.~Polymerakis,
\href{https://arxiv.org/abs/2507.17466}{On the spectral stability of finite coverings},
arXiv:2507.17466.
\bibitem{Buser} P.~Buser,
\href{https://doi.org/10.1007/978-0-8176-4992-0}{\emph{Geometry and Spectra of Compact
Riemann Surfaces}}, Birkh\"auser, 1992, reprinted 2010.
\bibitem{BC} P.~Buser and G.~Courtois,
\href{https://doi.org/10.1007/BF01446910}{Finite parts of the spectrum of a Riemann surface},
\emph{Math. Ann.} \textbf{287} (1990), 523--530.
\bibitem{GR} N.~Gro\ss e and M.~Rupflin,
\href{https://doi.org/10.1080/03605302.2019.1581805}{Sharp eigenvalue estimates
on degenerating surfaces}, \emph{Comm. Partial Differential Equations}
\textbf{44} (2019), 573--612. \href{https://arxiv.org/abs/1701.08491}{arXiv:1701.08491}.
\bibitem{HP} L.~Hatcher and B.~Petri,
\href{https://arxiv.org/abs/2610.07193}{Spectral gaps of double covers of hyperbolic surfaces},
arXiv:2610.07193 (2026).
\bibitem{Iwa} H.~Iwaniec,
\href{https://doi.org/10.1090/gsm/053}{\emph{Spectral Methods of Automorphic Forms}},
second edition, Graduate Studies in Mathematics 53, American Mathematical Society
and Revista Matem\'atica Iberoamericana, 2002.
\bibitem{JZ} L.~Ji and M.~Zworski,
\href{https://doi.org/10.1006/jfan.1993.1072}{The remainder estimate in spectral
accumulation for degenerating hyperbolic surfaces},
\emph{J. Funct. Anal.} \textbf{114} (1993), 412--420.
\bibitem{OR} J.-P.~Otal and E.~Rosas,
\href{https://doi.org/10.1215/00127094-2009-048}{Pour toute surface hyperbolique
de genre $g$, $\lambda_{2g-2}>1/4$}, \emph{Duke Math. J.}
\textbf{150} (2009), 101--115.
\bibitem{PW} Q.~Peng and P.~Wu,
\href{https://hexagonmath.org/2701.00193v1}{Generic simplicity of the scalar
Laplace spectrum on closed hyperbolic surfaces of genus at least three},
Hexagon 2701.00193v1 (2027).
\end{thebibliography}
\end{document}